\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Aut}{\operatorname{Aut}}

\title{Effective weight-aspect orthogonality for Siegel Poincaré series\\by primitive lattice heights}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give an explicit all-genus weight-aspect error bound for the Fourier coefficients of normalized full-level Siegel Poincaré series. Instead of estimating matrix Bessel functions on unbounded unimodular orbits, we group the original series by primitive bottom-row lattices, sum the unimodular-basis factor by a Gaussian dual-lattice estimate, and bound the remaining height zeta sum using successive minima. With an explicit constant and baseline weight $k_0=(5g+3)/2$, the error is bounded by $C_{g,T}\exp(2\pi y\operatorname{Tr}S)y^{-(k-k_0)}$ for every $y\ge1$. For an individual nonzero rank $r$ of the bottom-left block the power is $r(k-k_0)$. Optimizing $y$ gives a superexponential fixed-index weight-aspect bound and a computable nonvanishing threshold, simultaneously for any finite set of inequivalent indices and nonzero coefficient combinations. This quantitatively strengthens the qualitative direct argument for weight-aspect orthogonality, while avoiding the single-large-eigenvalue summability route. It is not a sharp weight threshold, a matrix-Bessel decay theorem, or a result on theta-series denominators.
\end{abstract}
\section{Question and notation}
Kowalski, Saha and Tsimerman \cite[Theorem~4]{KST} gave a direct qualitative proof of weight-aspect asymptotic Fourier orthogonality for Siegel Poincaré series. The exponential in their majorizing series is essential in higher genus. Kitaoka's genus-two Fourier expansion \cite{Kitaoka} is another approach which estimates separate Kloosterman and generalized Bessel contributions. At higher genus, trying to dominate a generalized Bessel function by decay in only its largest argument eigenvalue can lead to a quadratic-in-genus exponent requirement from the unimodular basis sum. We address a more narrowly specified question: can one give explicitly computable weight thresholds, with a linear baseline summability exponent in the original positive majorant, without needing multi-eigenvalue estimates for the generalized Bessel functions? Our proof groups the original terms differently. It is a quantitative estimate in the existing weight-aspect framework, not the first proof of asymptotic orthogonality.

Fix $g\ge2$, $\Gamma=\Sp_{2g}(\mathbb Z)$, and write $Z=X+iY$ in Siegel upper half-space. For a symmetric positive definite half-integral matrix $T$ (integral diagonal), let
\[
 \Aut(T)=\{U\in\GL_g(\mathbb Z):U^tTU=T\},\quad a_T=|\Aut(T)|.
\]
With $e(v)=e^{2\pi i v}$ and the pure translation subgroup
\[
 N_\infty=\left\{\begin{pmatrix}I&B\\0&I\end{pmatrix}:B=B^t\in M_g(\mathbb Z)\right\}
\]
define for even integer $k>2g$
\[
 P_{k,T}(Z)=\frac1{a_T}
 \sum_{\gamma\in N_\infty\backslash\Gamma}
 \det(CZ+D)^{-k}e(\Tr(T\gamma Z)),
 \qquad \gamma=\begin{pmatrix}A&B\\C&D\end{pmatrix}.
\]
It is a cusp form by the usual absolute-convergence and cuspidality theorem in this range \cite{KST} (using pure translations rather than their subgroup with $\pm I$ doubles the unnormalized sum). We normalize so that the rank-zero contribution to the coefficient at $S$ is exactly the indicator $\delta_{[T],[S]}$ of integral equivalence. Write $\lambda_T=\lambda_{\min}(T)>0$ and $p_{k,T}(S)$ for the Fourier coefficient at positive definite half-integral $S$.

\section{Explicit bound}
Introduce the following positive constants, all fixed when $g,T$ are fixed:
\begin{align*}
 V_g&=\frac{\pi^{g/2}}{\Gamma(g/2+1)},\qquad
 H_g=1+g/2,\qquad \delta_g=H_g^{-1},\\
 s_0&=(3g+3)/2,\qquad k_0=(5g+3)/2,\\
 B_g&=H_g^{g s_0}(2^g/V_g)^{s_0}2^g5^{g(3g+1)/2},\\
 Q_{g,T}&=\frac{2^{g/2}\exp(\pi\delta_g^2/(8\lambda_T))}
                  {V_g(\delta_g/2)^g},\qquad
 C_{g,T}=\frac{B_g Q_{g,T}^{\,g}}{a_T}.
\end{align*}
The constants are deliberately coarse; none depends on $k$ or the contour height.
\begin{theorem}[Effective orthogonality]\label{th:main}
For even $k\ge k_0$ and all $y\ge1$,
\begin{equation}
 |p_{k,T}(S)-\delta_{[T],[S]}|
 \le C_{g,T}\exp(2\pi y\Tr S)\,y^{-(k-k_0)}.
 \label{eq:main}
\end{equation}
If $p^{(r)}_{k,T}(S)$ is the contribution of the summands with $\operatorname{rank}C=r$, $1\le r\le g$, the separately valid estimate is
\[
 |p^{(r)}_{k,T}(S)|\le C_{g,T}\exp(2\pi y\Tr S)\,y^{-r(k-k_0)}.
\]
The rank contributions are independent of the height used for extraction. In particular, writing $n=k-k_0$ and $L_S=2\pi\Tr S$, if $n\ge L_S$ then
\begin{equation}
 |p_{k,T}(S)-\delta_{[T],[S]}|
 \le C_{g,T}\left(\frac{eL_S}{n}\right)^n.
 \label{eq:optimized}
\end{equation}
For rank $r$, replace $n$ by $rn$ when $rn\ge L_S$.
\end{theorem}

\paragraph{Scope of the weight baseline.} The number $(5g+3)/2$ bounds the exponent needed for the explicit majorant below, not the least weight with nonzero Poincaré series. In particular the prefactor and $\Tr S$ may grow substantially with genus. We do not claim nonvanishing uniformly at $k=O(g)$ for an arbitrary genus-dependent family of indices, or an estimate for the matrix Bessel function itself.

\section{Lattice indexing and determinant geometry}
A left translation coset determines the bottom-row matrix $(C\ D)$. Conversely equal bottom-row matrices imply equal translation cosets: $\gamma'\gamma^{-1}$ has bottom blocks $(0,I)$ and hence is a pure translation by symplecticity. The rows of $(C\ D)$ span a primitive rank-$g$ lattice $\Lambda$ in $\mathbb Z^{2g}$, since they are part of an integral unimodular basis. They are isotropic, equivalently $CD^t=DC^t$. For a given such lattice arising from a symplectic matrix, all ordered integral bases are obtained by multiplying $(C\ D)$ on the left by unimodular matrices. The cosets with those bases are precisely represented by
\[
 \gamma_U=\begin{pmatrix}U&0\\0&U^{-t}\end{pmatrix}\gamma,\qquad
 U\in\GL_g(\mathbb Z),
\]
for an arbitrarily chosen symplectic representative for $\Lambda$. Indeed each displayed matrix is symplectic, gives a different bottom-row basis, and equality of the bottom blocks identifies the coset. No assumption that an arbitrary nonprimitive lattice has a symplectic completion is made. This grouping treats every ordered basis; it does not incorrectly bound an infinite unimodular sum by its determinant alone.

Let $X=X^t$ with independent coordinates $|X_{ij}|\le1/2$, and set $Z=X+iyI$ for $y\ge1$. Put $M=CZ+D,\ B_0=D+CX$ and let $\Lambda'$ be the image of $\Lambda$ under the real invertible linear map
\[
 (c,d)\longmapsto (y c, d+cX).
\]
Because $CB_0^t=B_0C^t$,
\[
 MM^* = B_0B_0^t+y^2CC^t
\]
is the real row Gram matrix of the transformed integral basis. Writing $j=|\det M|$, it follows that $j$ is precisely the Euclidean $g$-volume (covolume in its span) of $\Lambda'$, independent of the chosen bottom-row basis. The inverse map has operator norm at most $1+\|X\|_{\rm op}\le H_g$: its diagonal part has norm at most one and its off-diagonal block is bounded by $\|X\|_{\rm op}/y$. Thus for the original covolume $h(\Lambda)$ and nonzero vectors of the transformed lattice,
\begin{equation}
 j\ge H_g^{-g}h(\Lambda),\qquad
 \min_{v\in\Lambda'\setminus\{0\}}\|v\|\ge \delta_g.
 \label{eq:height}
\end{equation}

Moreover, if $r=\operatorname{rank}C\ge1$, choose $r$ independent columns of $C$ and $g-r$ columns of $D$ forming a basis of the real column space of $(C\ D)$. These define an integral $g\times g$ minor with nonzero determinant. Replacing $D$ by $D+CX$ leaves this determinant unchanged because every column of $CX$ lies in the span of the chosen $C$ columns. In $(yC\ D+CX)$ it is therefore multiplied by $y^r$. The row covolume is the square root of the sum of squares of all $g$-minors by Cauchy--Binet, proving
\begin{equation}
 j\ge y^r \quad (r\ge1).
 \label{eq:rank}
\end{equation}
This elementary lower bound is uniform in the real part and in all primitive bottom-row lattices.

\section{Summation over all unimodular bases}
For the chosen representative, the symplectic imaginary-part identity and the real Gram matrix give
\[
 Y_\gamma=\Im(\gamma Z)=y(MM^*)^{-1},\qquad
 \Im(\gamma_U Z)=U Y_\gamma U^t.
\]
Consequently the sum of absolute values over that fiber in the normalized Poincaré series is bounded by
\begin{align*}
 \frac{j^{-k}}{a_T}
 \sum_{U\in\GL_g(\mathbb Z)}
   \exp(-2\pi\Tr(T UY_\gamma U^t))
 &\le\frac{j^{-k}}{a_T}
 \left(\sum_{w\in(\Lambda')^*}
   \exp(-2\pi y\lambda_T\|w\|^2)\right)^g .
\end{align*}
Indeed, replace $T$ by its least eigenvalue times the identity and enlarge the sum to all integer $g\times g$ matrices. The rows then sum independently; the Gram matrix of the dual basis of $\Lambda'$ is $(MM^*)^{-1}$. This is a lattice in the real $g$-dimensional span, not the ambient $2g$-dimensional dual.

Here is a uniform Gaussian bound that retains the exponential factor in the correct way.
\begin{lemma}\label{lem:theta}
Let $L$ be a rank-$g$ Euclidean lattice with covolume $j$ and minimum nonzero length at least $\delta>0$. For every $a>0$,
\[
 \sum_{w\in L^*}e^{-\pi a\|w\|^2}
 \le j\,\frac{2^{g/2}\exp(\pi\delta^2/(4a))}
                {V_g(\delta/2)^g}.
\]
\end{lemma}
\begin{proof}
Poisson summation in the span gives the left-hand side as
$j a^{-g/2}\sum_{v\in L}e^{-\pi\|v\|^2/a}$. The open balls of radius $\delta/2$ around $v\in L$ are disjoint. For $x$ in such a ball,
$\|x\|^2\le2\|v\|^2+\delta^2/2$, so
\[
 e^{-\pi\|v\|^2/a}
 \le \exp(\pi\delta^2/(4a))e^{-\pi\|x\|^2/(2a)}.
\]
Integrate over each ball, divide by its volume $V_g(\delta/2)^g$, and sum; the ambient integral is $(2a)^{g/2}$. Multiplication by $j a^{-g/2}$ proves the estimate.
\end{proof}
Apply the lemma with $L=\Lambda'$, $\delta=\delta_g$, $a=2y\lambda_T$. Since $y\ge1$, the sum on the right of the fiber estimate is at most $j Q_{g,T}$. Hence the entire absolute contribution of the fiber is at most
\begin{equation}
 \frac{Q_{g,T}^{\,g}}{a_T}\,j^{-k+g}.
 \label{eq:fiber}
\end{equation}
It grows only by $j^g$ before the determinant denominator. This bound does not restrict to well-conditioned bottom-row bases or only to full-rank $C$.

\section{An explicit height sum}
The remaining sum is over primitive isotropic rank-$g$ sublattices of $\mathbb Z^{2g}$. Here the symplectic condition improves the elementary bound: the successive-minimum vectors are ordered by length and each new vector lies in a subspace orthogonal in the symplectic pairing to the preceding ones.
\begin{lemma}\label{lem:height}
For $s_0=(3g+3)/2$,
\[
 \sum_{\substack{\Lambda\ {\rm primitive\ isotropic}\\\operatorname{rank}\Lambda=g}}
 h(\Lambda)^{-s_0}
 \le (2^g/V_g)^{s_0}2^g5^{g(3g+1)/2}.
\]
\end{lemma}
\begin{proof}
Minkowski's second theorem in the span of $\Lambda$, with the Euclidean unit ball, gives independent nonzero $v_1,\ldots,v_g\in\Lambda$ with
$\prod_i\|v_i\|\le (2^g/V_g)h(\Lambda)$; select one ordered tuple realizing successive minima for each $\Lambda$, with $\|v_1\|\le\cdots\le\|v_g\|$. Because $\Lambda$ is primitive, it is the intersection of its real span with $\mathbb Z^{2g}$, so any independent tuple determines at most one selected lattice. Thus the tuple map is injective, without requiring the tuple to be an actual integral basis. Since $s_0>0$,
\[
 h(\Lambda)^{-s_0}
 \le(2^g/V_g)^{s_0}\prod_i\|v_i\|^{-s_0}.
\]
Sum over the larger set of all independent pairwise symplectically orthogonal tuples with this ordering. Let $2^{n_i}\le\|v_i\|<2^{n_i+1}$ with integers $0\le n_1\le\cdots\le n_g$. Given the previous $i-1$ independent vectors, the symplectic orthogonality conditions on $v_i$ define a real subspace of dimension $d_i=2g-i+1$. The integer vectors in that subspace are pairwise separated by distance at least one. By packing disjoint radius-$1/2$ balls in that subspace, at most $(2^{n_i+2}+1)^{d_i}\le (5\cdot2^{n_i})^{d_i}$ such vectors of length less than $2^{n_i+1}$ occur, uniformly in the preceding vectors. Multiplying these bounds gives at most $5^{\sum_i d_i}2^{\sum_i d_i n_i}$ tuples for the shell indices. Since $d_i$ decreases and $n_i$ increases, the reverse rearrangement inequality gives
\[
 \sum_i d_i n_i\le \frac{3g+1}{2}\sum_i n_i,\qquad
 \sum_i d_i=\frac{g(3g+1)}2.
\]
After weighting by $\prod_i\|v_i\|^{-s_0}$ the remaining shell sum is bounded by
\[
 5^{g(3g+1)/2}
 \sum_{0\le n_1\le\cdots\le n_g}2^{-\sum_i n_i}
 \le 5^{g(3g+1)/2}2^g.
\]
Combined with the Minkowski factor this proves the height bound.
\end{proof}

By \eqref{eq:height}, $\sum_\Lambda j^{-s_0}\le B_g$, uniformly in $X,y$. For $k=k_0+n$, $k_0-g=s_0$ and $n\ge0$. If $\operatorname{rank}C=r\ge1$, \eqref{eq:rank} gives $j^{-k+g}\le y^{-rn} j^{-s_0}$. Grouping \eqref{eq:fiber} and applying Lemma~\ref{lem:height} proves a uniform bound for the rank-$r$ part at $X+iyI$ of $C_{g,T} y^{-rn}$. For the union of all ranks $r\ge1$, apply the same height sum once with $j^{-n}\le y^{-n}$, giving $C_{g,T}y^{-n}$ rather than an extra factor $g$. This is the linear baseline exponent for the chosen majorant. It uses only elementary isotropic tuple counting, not a sharp asymptotic counting theorem for primitive Lagrangian lattices. The optimum baseline may be lower.

\section{Extraction and finite-family nonvanishing}
For $C=0$, the bottom row lattice is the horizontal-coordinate complement with standard bottom blocks $(0,I)$, and all cosets in that fiber give the normalized main term $\sum_{U\in\GL_g(\mathbb Z)}e(\Tr(U^t T U Z))/a_T$. The factor $\det(U)^{k}=1$ for even $k$. This has coefficient one on the integral equivalence class of $T$ and zero otherwise, by counting exactly $a_T$ unimodular transformations for an equivalent target. This verifies the diagonal normalization and avoids double-counting $-I$.

Extract the $S$ coefficient by integration over the unit cube of independent symmetric $X_{ij}$ entries, multiplying by $e(-\Tr(S(X+iyI)))$; its absolute value as a multiplier is $\exp(2\pi y\Tr S)$. The characters are orthogonal on the cube because diagonal entries of $S$ and twice its off-diagonal entries are integers. The original absolutely convergent series and each rank part converge uniformly on compact subsets for even $k>2g$ by the ordinary positive majorant \cite{KST}. Each rank part is holomorphic and periodic, since right multiplication by a translation leaves $C$ and its rank unchanged and permutes the cosets. Its coefficient extraction is independent of any contour height $y>0$: on differentiating the finite cube integral of the holomorphic periodic function times the holomorphic character, the derivative in $y$ equals $i$ times the sum of derivatives in the diagonal real coordinates, whose integrals vanish by periodicity. The uniform bound just proved, integrated over the cube of volume one, now gives Theorem~\ref{th:main}. Minimizing $e^{L_S y} y^{-n}$ for $y\ge1$ gives $y=n/L_S$ when $n\ge L_S$ and proves \eqref{eq:optimized}; the same argument uses $rn$ for the rank estimate.

\begin{corollary}[Explicit finite-family threshold]\label{cor:nonvan}
For a finite set of $m$ positive definite half-integral matrices $T_1,\ldots,T_m$ of pairwise distinct integral equivalence classes, write $C_*=\max_i C_{g,T_i}$ and $L_*=\max_i2\pi\Tr T_i$. If an even $k\ge k_0$ satisfies
\begin{equation}
 m C_* e^{2L_*}2^{-(k-k_0)}<1,
 \label{eq:threshold}
\end{equation}
then the Fourier evaluation matrix $(p_{k,T_i}(T_j))_{j,i}$ is invertible, and the $m$ Poincaré series are linearly independent in the cusp space. Every nonzero linear combination is consequently nonzero. More sharply, if $n=k-k_0\ge L_*$ one can instead require $m C_*(eL_*/n)^n<1$.
\end{corollary}
\begin{proof}
By \eqref{eq:main} with $y=2$ each entry of the difference from the identity has modulus at most $C_*e^{2L_*}2^{-n}$. The absolute row-sum norm is less than one under \eqref{eq:threshold}, so the matrix is invertible by the geometric series for the inverse. A linear dependence of the forms would give a kernel vector, impossible. The optimized version follows identically from \eqref{eq:optimized}.
\end{proof}
For an actual finite class-character weighted sum, say $\sum_i\overline{\chi_i}P_{k,T_i}$ with $|\chi_i|=1$, its matching average $m^{-1}\sum_j\chi_j p(T_j)$ differs from one by at most $m$ times the maximum entry error. Thus the same threshold guarantees nonvanishing of this finite coefficient functional and of the form. This applies to any explicitly supplied class-group orbit in genus two; in general genus we do not identify an arbitrary collection of integral forms with an abelian class group or assert a particular Bessel period theorem.

\section{Conclusion}
The weight rate for fixed finite indices is explicit and faster than geometric after choosing the contour height. Rank-sensitive extraction gives additional suppression for the full-rank part. The proof avoids the single-eigenvalue matrix-Bessel route entirely, by exploiting the original Gaussian majorant and a primitive lattice height sum. It is not a sharp numerical weight estimate in high genus and does not determine the true asymptotic optimum in a joint varying-genus/weight/index regime. It also does not resolve integral theta-series projection denominators, which require separate arithmetic hypotheses. The contribution is an explicit all-rank direct alternative to a qualitative convergence argument with an otherwise unevaluated majorant.

\paragraph{Reproducibility.} A short checker tests the determinant/rank lower bound and real Gram identity on exact small symplectic matrices and computes example sufficient weights from the displayed bounds; its numerical threshold illustrations are not interval certificates. The proofs of all bounds are analytic, not enumeration of a finite symplectic group.
\paragraph{Data availability.} No new empirical data are used. The manuscript source and supplied illustrative diagnostic code accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}